\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,xcolor,hyperref}
\definecolor{ink}{RGB}{22,65,102}
\definecolor{accent}{RGB}{186,75,30}
\hypersetup{pdftitle={A Lean-Verified Line-Cut Proof of Busemann’s Inequality and Optimal Lattice Directions on the Sphere},
pdfauthor={C. M. Hong},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\ifdefined\pdfgentounicode
\input glyphtounicode
\fi
\newtheorem{mainthm}{Theorem}[section]
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\title[Line cuts and optimal lattice directions]{A Lean-Verified Line-Cut Proof of Busemann's Inequality\\ and Optimal Lattice Directions on the Sphere}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\thanks{Zenodo DOI \href{https://doi.org/10.5281/zenodo.25694491}{10.5281/zenodo.25694491}.}
\begin{document}
\begin{abstract}
We give a Lean-verified proof of Busemann's intersection inequality in three dimensions in normalized affine form. A moving cut replaces symmetrization. Centred ellipsoids give equality, while only balls maximize the limiting perpendicular-pair count among fixed star bodies of equal volume. After deleting a vanishing fraction of primitive lattice directions, the optimal minimum-degree coefficient in this family is $1.259737865\ldots$.
\end{abstract}
\maketitle
\section{Busemann’s inequality and the lattice comparison}\label{sec:cut}
\noindent
A vertical cut separates two points over an interval of width $|u-v|$, where $u,v$ are their abscissae. This width is also the Jacobian of the map from a line to its heights at $u,v$.

Let $K\subset\R^3$ be a star body about the origin of volume $4\pi/3$ with positive continuous radial function $\rho$. Allow unequal opposite radii. Set $f(X)=\rho(X/|X|)/|X|$ for $X\ne0$, $f(0)=0$ and
\[
 h(X)^2=\tfrac12\bigl(f(X)^2+f(-X)^2\bigr),\qquad H(x,y)=h(x,y,1),\qquad D(m,b)=h(m,-1,b)
\]
with $h\ge0$. For the line $y=mx+b$ put $k(x)=H(x,mx+b)$, $A(m,b)=\int_\R k^2$ and $V=\int_{\R^2}H^3$.
Here $A$ is the area of the projection of $K\cap\{Y=mX+bZ\}$ onto the $XZ$-plane, by $(X,Z)=s(x,1)$ with Jacobian $|s|$.

\begin{mainthm}
Integrating over $(m,b)$, we have
\[
 \underbrace{2\int_{\R^2}A^3\le\pi^2 V^2\le4\pi^4}_{\text{Busemann, affine form \cite{m}}}
 \qquad\qquad
 \underbrace{\int_{\R^2}D^2 A\le 2\pi^2}_{\text{lattice comparison}} .
\]
Equality throughout the first chain characterizes centred ellipsoids. Only the unit ball attains the second bound.
\end{mainthm}
\noindent
\textit{Proof.} Writing $X=s(x,y,1)$ gives $\int(f(x,y,1)^3+f(-x,-y,-1)^3)/2=2\pi$. Thus $V\le2\pi$ by power means, with equality precisely for even $f$. Also $\int D^3=V$ by $D(m,b)=H(m/b,-1/b)/|b|$ and the Jacobian $|b|^{-3}$.

\subhead{Cut the mass $k^3$.}
At $x$ put $F=\int_{-\infty}^x k^3$, $G=\int_x^\infty k^3$, $r=\sqrt{FG}$ and $L=F+G$. For any $d>0$,
\[
 \left(\arcsin\frac{F-G}{L}\right)'=\frac{k^3}r,\qquad
 r^2+2d^3\frac{k^3}r-3d^2k^2=\frac{(r-dk)^2(r+2dk)}r\ge0 .
\]
The angle increases by $\pi$. A pair $u<v$ contributes to $FG$ over a length $v-u$. Integration~gives
\begin{equation}
 6d^2 A\le4\pi d^3+2\int FG=4\pi d^3+\iint |u-v|k(u)^3k(v)^3\,\dd u\,\dd v. \label{eq:cut}
\end{equation}
Integrating the double integral over $m,b$ gives $V^2$ since $(m,b)\mapsto(mu+b,mv+b)$ has Jacobian $|u-v|$.
Choose $d=A/\pi$ in \eqref{eq:cut} to get $A^3\le\pi^2\int FG$, hence the first chain. Choose $d=D$ to get $6\int D^2 A\le4\pi V+V^2\le12\pi^2$. 
\newpage
\subhead{Relation to earlier proofs.}
The first choice gives the sharp one-dimensional reversed Hardy--Littlewood--Sobolev inequality \cite{d} with kernel $|u-v|$ applied diagonally to $k^3$. The Jacobian implements the classical random-simplex reduction \cite{sw} in affine coordinates. See \cite{c} for Radon extremizers. H\"older and Busemann also give $\int D^2A\le V^{2/3}(\int A^3)^{1/3}\le2\pi^2$. The second choice gives ball rigidity directly.

\subhead{Why ellipsoids?}
Equality forces $f$ even and, by continuity, $r=dk$ everywhere on almost every line. Thus
\[
 ((F-G)/r)'=L^2/(2d^3),\qquad
 k^{-2}=d^2\bigl(4+((F-G)/r)^2\bigr)/L^2.
\]
So $k^{-2}$ is quadratic. Interpolation at $-1,0,1$ extends this to all lines by continuity, using $x=x_0+\varepsilon y$ and $\varepsilon\to0$ for verticals. Hence $H^{-2}$ is separately quadratic. On $y=\pm x$ the quartic term vanishes and the two cubic coefficients have both sum and difference zero. Since $H^{-2}\gg1+x^2+y^2$, completing squares gives $H(x,y)=sQ(ax+b,cy+\tau x+e)$ with $Q(x,y)=(1+x^2+y^2)^{-1/2}$ and $a,c,s>0$. For $X\ne0$,
\[
 f(X)^{-2}=s^{-2}\bigl(X_3^2+(aX_1+bX_3)^2+(cX_2+\tau X_1+eX_3)^2\bigr)
\]
by homogeneity and continuity. Completing squares gives this form for every centred ellipsoid.

Conversely, $s^3=ac$ by normalization. On $y=mx+j$ set $M=(cm+\tau)/a$, $J=cj+e-bM$. Completing the square gives $A=\pi s^2Q(M,J)/a$. The Jacobian is $c^2/a$ and $\int Q^3=2\pi$, giving equality throughout the first chain.

\subhead{Why only the ball?}
For $d=D$ the vectors $(F-G,2r)$ have length $L$. At $u\ne v$ their determinant has modulus $L^2|u-v|k(u)k(v)/d$ by the derivative above. Hence $|u-v|k(u)k(v)\le d$, now on every line by continuity. For $X=(u,mu+b,1)$ and $Y=(v,mv+b,1)$,
\[
 X\times Y=(u-v)(m,-1,b).
\]
Thus $h(X)h(Y)\le h(X\times Y)$ for all independent pairs by scaling and continuity. 

For an orthonormal triple multiply $h(X)h(Y)\le h(Z)$ and $h(X)h(Z)\le h(Y)$ to get $h(X)\le1$. Equal volume forces $f=h=1$ on the sphere. For the ball $A=\pi D$ and $\int D^3=2\pi$, as required.\hfill$\square$
\section{Perpendicular pairs and the minimum degree}
Normalize the primitive vectors of $RK\cap\Z^3$ to form $P_R$, retaining both signs when present. Set $N_R=|P_R|$. Write $W(U,V)$ for the ordered perpendicular-pair count in $U\times V$, $E(U)=W(U,U)/2$ and $\delta(U)$ for the minimum perpendicular degree. Put
\[
 \alpha=\frac{4\pi}{3\zeta(3)},\qquad C=\frac{6}{\zeta(3)\alpha^{4/3}},\qquad
 B_K=\frac{C}{2\pi^2}\int_{\R^2}D^2 A .
\]
\subhead{Sharp bounds.}
For every fixed $K$ as in Section~\ref{sec:cut} and $S_R\subseteq P_R$ with $|S_R|/N_R\to1$,
\[
 \lim_{R\to\infty}\frac{E(P_R)}{N_R^{4/3}}=B_K\le C,
 \qquad \limsup_{R\to\infty}\frac{\delta(S_R)}{|S_R|^{1/3}}\le\frac{4B_K}{3}\le\frac{4C}{3}.
\]
Only the ball attains $C$, and it attains $4C/3$ after thinning. Compare the box construction \cite{s}. In the ball, pairs give flags $\Z v\subset u^\perp\cap\Z^3$ of heights $|v|,|u|$, so the $R^4$ growth already appears in \cite{h}.

\newpage
\subhead{Count from two radii.}
We claim $N_R\sim\alpha R^3$ and, for fixed $a\ge1$,
\begin{equation}
 \frac{W(P_R,P_{aR})}{R^4}\longrightarrow
 \frac{a^2}{\zeta(2)\zeta(3)}\int_{\R^2}D^2 A . \label{eq:count}
\end{equation}
For $v=ju$ with $u$ primitive and $j$ a positive integer, let $w_R(v)$ count primitive partners in $aRK\cap u^\perp$, divided by $jR$. Suppose $v/R\to X$ with $X$ on no plane normal to a nonzero integer vector.

Take a shortest nonzero vector $e$ of $\Lambda=u^\perp\cap\Z^3$, of length $\lambda$. It is primitive. Choose integral $z$ with $e\cdot z=1$. Then $e'=u\times z$ gives $e\times e'=u$. Adjoining an integral vector of dot product one with $u$ gives determinant one, so $e,e'$ form a basis. Reducing $e'$ modulo $e$ gives $\lambda|e'|\le2|u|$ since $|e'|\ge\lambda$ and its projection on $e$ has length at most $\lambda/2$. 

Now $\lambda\to\infty$, since a bounded subsequence would repeat a vector perpendicular to $X$. Hence $|e'|/R\to0$.

Fix the ratio $T/R>0$. Project $\Lambda/T$ onto coordinates 1 and 3. Cells have area $|u_2|/T^2$ and vanishing diameter. The planes tend to $y=mx+bz$ with $p=(m,b)=(-X_1/X_2,-X_3/X_2)$. Assign each cell the indicator of $K$ at its lifted corner. These functions have bounded support and converge off the limiting section boundary, null since it meets each ray once. Thus the scaled count tends to $A(p)$.

Omit the central row $\Z e$. Its $O_K(1+T/\lambda)$ points have scaled area $o(1)$. In a disk of radius $L$ the other rows contain $O(L^2/|u|)$ points, since at most $2L\lambda/|u|$ rows meet the disk with at most $1+2L/\lambda$ points each and any point requires $L\ge\lambda$. 

Off the row, divisibility by $d$ changes the scale to $T=aR/d$. In M\"obius inversion the counts times $|u_2|/(aR)^2$ are thus dominated by $O_K(d^{-2})$. Restore at most two primitive points. Since $j|u_2|/R\to|X_2|$,
\[
 w_R(v)\to\frac{a^2 A(p)}{\zeta(2)|X_2|},\qquad w_R(v)\ll_{K,a}R/|v|\quad(v\in RK).
\]
Sum over primitive $v\in RK$ and divide by $R^3$. For each divisor $d$ in this second inversion use cubes of side $d/R$ at corners $v/R$ for $v\in d\Z^3$, assigning zero at zero and outside $K$. On a fixed box the weights are dominated by $O_{K,a}(1/|X|)$ since $|X|\le(1+\sqrt3)|v|/R$ in each cube with nonzero corner. 

Almost every $X$ avoids $\partial K$ and the exceptional planes. Dominated convergence in $X$ and then against $d^{-3}$ gives \eqref{eq:count} since
\[
 \int_K A(p)/|X_2|\,\dd X=\int D^2 A
\]
by $X=s(m,-1,b)$ with Jacobian $s^2$. Unit weights give $N_R\sim\alpha R^3$.

\subhead{Look at the outer shell.}
Taking $a=1$ gives the pair limit. For fixed $0<t<1$, take scale $tR$ and $a=1/t$ in \eqref{eq:count}. Counting full degrees at surviving vertices outside $P_{tR}$ gives
\[
 (|S_R|-N_{tR})\delta(S_R)\le W(P_R,P_R)-W(P_{tR},P_R).
\]
Divide by $N_R^{4/3}$. The upper degree ratio is at most $2B_K(1-t^2)/(1-t^3)$ in the limit. Let $t\uparrow1$ to get $4B_K/3$.

\newpage
\subhead{Attainment.}
At $R=m^2+1$ for even $m\ge2$, the full ball has a vertex of degree four. As in the exact-$n$ proof \cite{hong}, delete circles normal to primitive $v$ with $|v|\le H_0=(R\log R)^{1/4}$. The row count bounds the loss by
\[
 O\Bigl(R^2\sum_{0<|v|\le H_0}|v|^{-1}\Bigr)=O(R^2H_0^2)=o(R^3)
\]
points. For a survivor $u$, a nonzero coordinate cross product gives $|u|\ge\lambda>H_0$. Its circle loses at most two points per deleted circle. 

Rows spaced $|u|/\lambda\ge\lambda/2$ apart give $\pi T^2/|u|+O(T/\lambda)$ points in a disk of radius $T\ge\lambda$ by monotonicity of the chord lengths on each half. Inverting up to $R/\lambda$ as in \cite{hong} (compare \cite{w}) gives degree at least
\[
 6R^2/(\pi|u|)-O(R\log R/H_0+H_0^3).
\]
Since $6/\pi=(4C/3)\alpha^{1/3}$, this suffices.\hfill$\square$

\section*{Verification}
Lean 4.37.1 with Mathlib v4.37.1 verifies both inequalities in the stated affine coordinates, both equality cases and the lattice results. Kernel and Nanoda replay passed with only standard axioms and no \texttt{sorry}. Source ID \texttt{48a4bfacd4e036ad}.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.


\begingroup
\begin{thebibliography}{9}\raggedright\setlength{\itemsep}{1.5pt}
\bibitem{m} E. Milman, S. Shabelman and A. Yehudayoff, \href{https://arxiv.org/abs/2408.08171}{Fixed and periodic points of the intersection body operator}, Invent. Math. \textbf{241} (2025), 509--558.
\bibitem{c} M. Christ, \href{https://arxiv.org/abs/1106.0719}{Extremizers of a Radon transform inequality}, arXiv:1106.0719 (2011).
\bibitem{d} J. Dou and M. Zhu, \href{https://arxiv.org/abs/1309.1974}{Reversed Hardy--Littlewood--Sobolev inequality}, \href{https://doi.org/10.1093/imrn/rnu241}{IMRN 2015, 9696--9726}, Thm.~1.2 and Cor.~1.3.
\bibitem{s} J. Solymosi and J. Tidor, \href{https://arxiv.org/abs/2612.39750}{Tight examples for the Szemer\'edi--Trotter theorem}, arXiv:2612.39750 (2026), Prop.~2.1.
\bibitem{h} T. Horesh and Y. Karasik, \href{https://arxiv.org/abs/2202.12724}{Counting flags of primitive lattices}, arXiv:2202.12724 (2022), Thm.~1.1.
\bibitem{w} I. Wigman, \href{https://arxiv.org/abs/math/0305066}{Counting singular matrices with primitive row vectors}, Monatsh. Math. \textbf{144} (2005), 71--84.
\bibitem{sw} R. Schneider and W. Weil, \emph{Stochastic and Integral Geometry}, Springer (2008), \S8.6, Thms.~8.6.1--8.6.2.
\bibitem{hong} C. M. Hong, \emph{Erd\H{o}s Problem 605: A Short, Lean-Verified Proof by Deleting Great Circles}, Zenodo (2026). DOI \href{https://doi.org/10.5281/zenodo.25694489}{10.5281/zenodo.25694489}.
\end{thebibliography}
\endgroup
\end{document}